\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Arithmetic Functions, Dirichlet Convolution, and M\"obius Inversion in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{MobiusDirichlet.lean}, namespace \texttt{MobiusDirichlet}) developing the classical algebraic and combinatorial theory of arithmetic functions $\mathbb{N} \to \mathbb{Z}$ under Dirichlet convolution. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we establish: (i) finite integer sum reindexing via list permutations and unique prime factorization (via smallest prime factor search); (ii) the commutative ring structure of arithmetic functions under pointwise addition and Dirichlet convolution $(f * g)(n) = \sum_{d \mid n} f(d) g(n/d)$, with identity $\varepsilon(n) = [n = 1]$, on positive integers; (iii) an explicit recursive Dirichlet inverse and the exact unit characterization that $f$ is invertible if and only if $f(1) = 1$ or $f(1) = -1$; (iv) preservation of multiplicativity under both Dirichlet convolution and Dirichlet inversion, together with the prime-power equality criterion for multiplicative functions; (v) the M\"obius function $\mu$, its multiplicativity, the fundamental identity $\mu * \zeta = \varepsilon$, the classic M\"obius inversion equivalence $g = f * \zeta \iff f = g * \mu$, and the general formula $h^{-1} = \mu \cdot h$ for completely multiplicative $h$; (vi) Euler's totient $\varphi$, Gauss's sum identity $\sum_{d \mid n} \varphi(d) = n$, the M\"obius inversion $\varphi(n) = \sum_{d \mid n} \mu(d)(n/d)$, multiplicativity, and the prime-power formula $\varphi(p^k) = p^k - p^{k-1}$; (vii) the divisor count $\tau = \zeta * \zeta$, divisor sum $\sigma = \mathrm{id} * \zeta$, and generalized $\sigma_k = \mathrm{id}_k * \zeta$, their multiplicativity, prime-power formulas, M\"obius inversions, and the cross-identity $\sum_{d \mid n} \varphi(d)\sigma(n/d) = n\tau(n)$; and (viii) Liouville's function $\lambda(n) = (-1)^{\Omega(n)}$, its complete multiplicativity, the divisor-sum identity $\sum_{d \mid n} \lambda(d) = [\text{$n$ is a square}]$, its M\"obius inversion $\lambda = \mathbf{1}_{\square} * \mu$, the inverse identity $\lambda^{-1} = |\mu|$, and $\sum_{d \mid n} |\mu(d)| = 2^{\omega(n)}$. All 34 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 11A25, 05A19.\\
\textbf{Keywords:} arithmetic functions, Dirichlet convolution, M\"obius inversion, Euler totient function, divisor functions, Liouville function, multiplicative functions, Lean~4 formalization.

\section{Introduction}

Arithmetic functions and Dirichlet convolution form the algebraic backbone of elementary and analytic number theory \cite{apostol1976,hardywright2008,niven1991}. Viewed as a ring under pointwise addition and divisor-sum convolution, the space of integer-valued arithmetic functions turns classical number-theoretic identities---such as Gauss's identity $\sum_{d \mid n} \varphi(d) = n$, M\"obius inversion, and the square-indicator identity $\sum_{d \mid n} \lambda(d) = \mathbf{1}_{\square}(n)$---into effortless algebraic manipulations governed by associativity, commutativity, invertibility, and multiplicativity.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{MobiusDirichlet.lean}, namespace \texttt{MobiusDirichlet}, 2{,}538 lines, 110{,}207 bytes). Every definition, lemma, and theorem is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library, with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, no compiler warnings, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 34 declarations are archived in \texttt{anc/verification.log}.

\section{Primes, Factorization, and Divisor Reindexing}

To remain completely self-contained in Lean core, Section~1 of \texttt{MobiusDirichlet.lean} develops integer list summation (\texttt{listSumInt}) with linearity, filtering, single-element collapse (\texttt{listSumInt\_eq\_single}), permutation invariance (\texttt{listSumInt\_map\_perm}), and product-of-sums expansion (\texttt{listSumInt\_mul\_sum}). A central structural tool is \texttt{perm\_of\_nodup\_mem\_iff}: any two duplicate-free lists with the same membership predicate are permutations of one another, allowing clean bijection-based sum reindexing without importing a finite-set library.

Section~2 defines primality by \texttt{IsPrime p := 2 <= p /\textbackslash{} forall d, d | p -> d = 1 \textbackslash/ d = p}, proves Euclid's lemma (\texttt{prime\_dvd\_mul}) and the divisor classification of prime powers (\texttt{dvd\_prime\_pow\_iff}), and constructs a terminating smallest-prime-factor search (\texttt{minFac}). Repeated division by \texttt{minFac} produces a prime-factor list with multiplicity (\texttt{primeFactorList}), whose uniqueness up to permutation is proved directly (\texttt{primeFactorList\_unique}):

\begin{theorem}[Unique Prime Factorization and Additivity]
For all positive integers $m, n$ and every prime $p$ and $k \in \mathbb{N}$:
\begin{enumerate}
\item The product of \texttt{primeFactorList n} equals $n$ (\texttt{prod\_primeFactorList}), and any list of primes with product $n$ is a permutation of \texttt{primeFactorList n} (\texttt{primeFactorList\_unique}).
\item $\Omega(n) := |\texttt{primeFactorList n}|$ satisfies $\Omega(mn) = \Omega(m) + \Omega(n)$ (\texttt{bigOmega\_mul}) and $\Omega(p^k) = k$ (\texttt{bigOmega\_pow}).
\item $\omega(n) := |\texttt{dedupNat (primeFactorList n)}|$ satisfies $\omega(mn) = \omega(m) + \omega(n)$ for coprime $m, n$ (\texttt{omega\_mul\_coprime}) and $\omega(p^k) = 1$ for $k \ge 1$ (\texttt{omega\_prime\_pow}).
\item A positive integer $n$ is squarefree (\texttt{IsSquarefree n}, i.e., \texttt{(primeFactorList n).Nodup}) if and only if no prime square $p^2$ divides $n$ (\texttt{isSquarefree\_iff\_no\_prime\_sq\_dvd}).
\item Every integer $n \ge 2$ splits as $n = p^k m$ with $p$ prime, $k \ge 1$, $0 < m < n$, and $\gcd(p^k, m) = 1$ (\texttt{coprime\_split\_lt}).
\end{enumerate}
\end{theorem}

We also establish a prime-count characterization of perfect squares (\texttt{IsSquare}): $p^k$ is a square iff $k$ is even (\texttt{isSquare\_prime\_pow\_iff}), and for coprime positive $m, n$, $mn$ is a square iff both $m$ and $n$ are squares (\texttt{isSquare\_mul\_coprime\_iff}).

Section~3 defines the duplicate-free divisor list $\texttt{divisors n}$ of positive divisors of $n$ (with $\texttt{divisors 0 = []}$) and proves three permutation theorems:
\begin{itemize}
\item \emph{Complementarity involution} (\texttt{divisors\_map\_div\_perm}): $d \mapsto n/d$ permutes $\texttt{divisors n}$, giving $\sum_{d \mid n} f(n/d) = \sum_{d \mid n} f(d)$ (\texttt{divSum\_div\_eq}).
\item \emph{Prime powers} (\texttt{divisors\_prime\_pow\_perm}): $\texttt{divisors}(p^k)$ is a permutation of $[1, p, \dots, p^k]$.
\item \emph{Coprime factorization} (\texttt{divisors\_coprime\_mul\_perm}): for coprime $m, n > 0$, $(a, b) \mapsto ab$ bijects $\texttt{divisors m} \times \texttt{divisors n}$ onto $\texttt{divisors}(mn)$.
\end{itemize}
The coprime factorization relies on the elementary gcd identity $\gcd(d / \gcd(d, m), m / \gcd(d, m)) = 1$ (\texttt{coprime\_div\_gcd}), showing that every $d \mid mn$ decomposes uniquely as $d = \gcd(d, m)\gcd(d, n)$.

\section{The Commutative Ring of Arithmetic Functions and Units}

We represent arithmetic functions as $\texttt{ArithFn := Nat -> Int}$ and define agreement on positive integers by $\texttt{EqPos f g := forall n, 0 < n -> f n = g n}$. Pointwise addition (\texttt{addFn}), negation (\texttt{negFn}), subtraction (\texttt{subFn}), and zero (\texttt{zeroFn}) satisfy all abelian group axioms pointwise. Define the Dirichlet identity $\varepsilon(n) = [n = 1]$ (\texttt{dirichletId}), $\zeta(n) = [n \ne 0]$ (\texttt{zeta}), $\mathrm{id}(n) = n$ (\texttt{idFn}), and $\mathrm{id}_k(n) = n^k$ (\texttt{powFn k}).

\begin{definition}[Dirichlet Convolution]
For $f, g : \mathbb{N} \to \mathbb{Z}$, the Dirichlet convolution is
\[
(f * g)(n) := \sum_{d \mid n} f(d)\,g(n/d) \qquad (\texttt{dConv f g n}),
\]
with $(f * g)(0) = 0$ by the empty divisor list at $0$.
\end{definition}

\begin{theorem}[Commutative Ring Structure]
For all arithmetic functions $f, g, h : \mathbb{N} \to \mathbb{Z}$:
\begin{enumerate}
\item $(f * g)(n) = (g * f)(n)$ for all $n \in \mathbb{N}$ (\texttt{dConv\_comm}).
\item $((f * g) * h)(n) = (f * (g * h))(n)$ for all $n \in \mathbb{N}$ (\texttt{dConv\_assoc}).
\item $\varepsilon * f = f$ and $f * \varepsilon = f$ modulo \texttt{EqPos} (\texttt{dConv\_id\_left}, \texttt{dConv\_id\_right}).
\item $(f + g) * h = f * h + g * h$ and $f * (g + h) = f * g + f * h$ for all $n \in \mathbb{N}$ (\texttt{dConv\_add\_left}, \texttt{dConv\_add\_right}).
\end{enumerate}
\end{theorem}
\begin{proof}
Commutativity follows directly from \texttt{divSum\_div\_eq} and the involution $n / (n / d) = d$. Associativity identifies both iterated sums with the sum of $f(a)g(b)h(c)$ over the same duplicate-free set of ordered positive factorizations $abc = n$ (\texttt{perm\_of\_nodup\_mem\_iff}). The identity laws collapse the sum via \texttt{listSumInt\_eq\_single} at $d = 1$. Distributivity follows from \texttt{listSumInt\_map\_add} and integer distributivity.
\end{proof}

We also record absorption by zero, negation compatibility, subtraction distributivity, and congruence under \texttt{EqPos} (\texttt{dConv\_congr}). A function $g$ is a \emph{Dirichlet inverse} of $f$ (\texttt{IsDirichletInv f g}) if $f * g = \varepsilon$ on positive integers, and $f$ is a \emph{unit} (\texttt{IsUnit f}) if such a $g$ exists.

\begin{theorem}[Uniqueness of Inverses and Unit Characterization]
\leavevmode
\begin{enumerate}
\item Any two Dirichlet inverses of $f$ agree on all positive integers (\texttt{dInv\_unique}).
\item Over $\mathbb{Z}$, $f$ is a unit under Dirichlet convolution if and only if $f(1) = 1$ or $f(1) = -1$ (\texttt{isUnit\_iff}).
\item For units $f$ and $g$, the explicit recursive inverse \texttt{dInv} satisfies $\texttt{dInv}(f * g) = \texttt{dInv}(f) * \texttt{dInv}(g)$ modulo \texttt{EqPos} (\texttt{dInv\_dConv}).
\end{enumerate}
\end{theorem}
\begin{proof}
Uniqueness follows from associativity and commutativity: $g = g * (f * h) = (f * g) * h = h$. If $f * g = \varepsilon$, evaluating at $n = 1$ yields $f(1)g(1) = 1$ in $\mathbb{Z}$, forcing $f(1) = \pm 1$ (\texttt{int\_mul\_eq\_one\_left}). Conversely, when $f(1)^2 = 1$, define \texttt{dInv f} recursively by $\texttt{dInv f 0} = 0$, $\texttt{dInv f 1} = f(1)$, and for $n \ge 2$,
\[
\texttt{dInv f } n := -f(1) \sum_{\substack{d \mid n \\ d > 1}} f(d)\,\texttt{dInv f }(n/d).
\]
Splitting the divisor sum at $d = 1$ directly verifies $(f * \texttt{dInv f})(n) = \varepsilon(n)$ (\texttt{dConv\_dInv\_self}).
\end{proof}

\section{Multiplicativity and the Prime-Power Criterion}

An arithmetic function $f$ is \emph{multiplicative} (\texttt{IsMultiplicative f}) if $f(1) = 1$ and $f(mn) = f(m)f(n)$ for all coprime positive $m, n$; it is \emph{completely multiplicative} (\texttt{IsCompletelyMultiplicative f}) if $f(mn) = f(m)f(n)$ holds for all positive $m, n$. The functions $\varepsilon$, $\zeta$, $\mathrm{id}$, and $\mathrm{id}_k$ are proved multiplicative (the latter three completely multiplicative), and pointwise products preserve multiplicativity (\texttt{isMultiplicative\_mulPt}).

\begin{theorem}[Preservation and Prime-Power Criterion]
\leavevmode
\begin{enumerate}
\item If $f$ and $g$ are multiplicative, then $f * g$ is multiplicative (\texttt{isMultiplicative\_dConv}).
\item If $f$ is multiplicative, then its Dirichlet inverse \texttt{dInv f} is multiplicative (\texttt{isMultiplicative\_dInv}).
\item If $h$ is completely multiplicative, then $(f \cdot h) * (g \cdot h) = (f * g) \cdot h$ modulo \texttt{EqPos} (\texttt{dConv\_mulPt\_of\_completelyMultiplicative}).
\item Two multiplicative functions agree on all positive integers if and only if they agree on every prime power $p^k$ with $k \ge 1$ (\texttt{eqPos\_of\_isMultiplicative\_prime\_pow}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) reindexes $\texttt{divisors}(mn)$ via \texttt{divisors\_coprime\_mul\_perm} and factors $(mn)/(ab) = (m/a)(n/b)$, using coprimality of $a, b$ and of $m/a, n/b$. Part~(2) proceeds by strong induction on $N = mn$: for coprime $m, n \ge 2$, subtracting the $d = 1$ term from $(f * f^{-1})(mn) = (f * f^{-1})(m)(f * f^{-1})(n) = 0$ and applying the inductive hypothesis to every proper quotient $(m/a)(n/b) < mn$ yields $f^{-1}(mn) = f^{-1}(m)f^{-1}(n)$. Part~(3) pulls $h(d)h(n/d) = h(n)$ out of each summand. Part~(4) follows by strong induction on $n$ using \texttt{coprime\_split\_lt}.
\end{proof}

\section{The M\"obius Function and M\"obius Inversion}

Define the M\"obius function $\mu : \mathbb{N} \to \mathbb{Z}$ (\texttt{mu}) by $\mu(0) = 0$, $\mu(n) = (-1)^{\Omega(n)}$ if $n$ is squarefree, and $\mu(n) = 0$ otherwise. Then $\mu(1) = 1$ (\texttt{mu\_one}), $\mu(p) = -1$ for prime $p$ (\texttt{mu\_prime}), and $\mu(p^k) = 0$ for $k \ge 2$ (\texttt{mu\_prime\_pow}).

\begin{theorem}[M\"obius Identity, Inversion, and Completely Multiplicative Inverses]
\leavevmode
\begin{enumerate}
\item $\mu$ is multiplicative (\texttt{mu\_isMultiplicative}).
\item $\mu * \zeta = \varepsilon$ and $\zeta * \mu = \varepsilon$ on all positive integers (\texttt{dConv\_mu\_zeta}, \texttt{dConv\_zeta\_mu}), so $\mu = \zeta^{-1}$ (\texttt{mu\_eq\_dInv\_zeta}).
\item \textbf{Classic M\"obius Inversion:} For all $f, g : \mathbb{N} \to \mathbb{Z}$,
\[
\bigl(\forall n \ge 1,\; g(n) = (f * \zeta)(n)\bigr) \iff \bigl(\forall n \ge 1,\; f(n) = (g * \mu)(n)\bigr)
\quad (\texttt{mobius\_inversion\_iff}),
\]
and in explicit summation form (\texttt{mobius\_inversion\_sum}): if $g(n) = \sum_{d \mid n} f(d)$ for all $n \ge 1$, then $f(n) = \sum_{d \mid n} \mu(d)\,g(n/d)$ for all $n \ge 1$.
\item If $h$ is completely multiplicative, then $h^{-1} = \mu \cdot h$ on all positive integers (\texttt{dInv\_of\_completelyMultiplicative}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) follows from \texttt{isSquarefree\_mul\_iff\_coprime} and \texttt{bigOmega\_mul}. For~(2), both $\mu * \zeta$ and $\varepsilon$ are multiplicative, so by \texttt{eqPos\_of\_isMultiplicative\_prime\_pow} it suffices to check $n = p^k$ ($k \ge 1$), where \texttt{divisors\_prime\_pow\_perm} yields $\sum_{i=0}^k \mu(p^i) = \mu(1) + \mu(p) = 1 - 1 = 0 = \varepsilon(p^k)$. Part~(3) follows immediately from associativity and $\mu * \zeta = \zeta * \mu = \varepsilon$. Part~(4) applies \texttt{dConv\_mulPt\_of\_completelyMultiplicative} to $h = \zeta \cdot h$ and $\mu \cdot h$.
\end{proof}

\section{Euler's Totient Function}

Define Euler's totient $\varphi(n) := |\{k \in \{0, \dots, n - 1\} \mid \gcd(k, n) = 1\}|$ (\texttt{totient}) and its integer lift \texttt{phiFn}.

\begin{theorem}[Euler's Totient Identities]
\leavevmode
\begin{enumerate}
\item \textbf{Gauss's Sum Identity:} For all $n \ge 1$, $\sum_{d \mid n} \varphi(d) = n$, i.e., $\varphi * \zeta = \mathrm{id}$ modulo \texttt{EqPos} (\texttt{dConv\_phi\_zeta}).
\item \textbf{M\"obius Inversion Formula:} For all $n \ge 1$, $\varphi(n) = \sum_{d \mid n} \mu(d)(n/d)$, i.e., $\varphi = \mu * \mathrm{id}$ modulo \texttt{EqPos} (\texttt{phi\_eq\_dConv\_mu\_id}, \texttt{phi\_eq\_sum\_mu\_div}).
\item $\varphi$ is multiplicative (\texttt{phi\_isMultiplicative}).
\item For prime $p$ and $k \ge 1$, $\varphi(p) = p - 1$ (\texttt{totient\_prime}) and $\varphi(p^k) = p^k - p^{k-1}$ (\texttt{totient\_prime\_pow}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), partition $\{0, 1, \dots, n - 1\}$ into disjoint fibers $F_g = \{gj \mid 0 \le j < n/g,\; \gcd(j, n/g) = 1\}$ indexed by $g \in \texttt{divisors n}$. Each fiber has cardinality $\varphi(n/g)$, and the union equals $\{0, \dots, n - 1\}$ via $k \mapsto (\gcd(k, n), k / \gcd(k, n))$, using \texttt{coprime\_div\_gcd}. Reindexing via \texttt{divSum\_div\_eq} yields $\sum_{d \mid n} \varphi(d) = n$. Part~(2) applies \texttt{mobius\_inversion\_iff} to~(1). Part~(3) follows from \texttt{isMultiplicative\_dConv} applied to $\mu$ and $\mathrm{id}$. Part~(4) evaluates $\mu * \mathrm{id}$ on $p^k$ using \texttt{divisors\_prime\_pow\_perm}.
\end{proof}

\section{Divisor Count $\tau$, Divisor Sum $\sigma$, and Generalized $\sigma_k$}

We define $\tau := \zeta * \zeta$ (\texttt{tauFn}), $\sigma := \mathrm{id} * \zeta$ (\texttt{sigmaFn}), and $\sigma_k := \mathrm{id}_k * \zeta$ (\texttt{sigmaKFn k}), and prove their explicit forms $\tau(n) = |\texttt{divisors n}|$, $\sigma(n) = \sum_{d \mid n} d$, and $\sigma_k(n) = \sum_{d \mid n} d^k$ (\texttt{tauFn\_eq\_card\_divisors}, \texttt{sigmaFn\_eq\_sum\_divisors}, \texttt{sigmaKFn\_eq\_sum\_divisors}).

\begin{theorem}[Divisor Functions and Cross-Identity]
\leavevmode
\begin{enumerate}
\item $\tau$, $\sigma$, and $\sigma_k$ are multiplicative (\texttt{tau\_isMultiplicative}, \texttt{sigma\_isMultiplicative}, \texttt{sigmaK\_isMultiplicative}).
\item For prime $p$ and $k \in \mathbb{N}$: $\tau(p^k) = k + 1$ (\texttt{tau\_prime\_pow}), $\sigma(p) = p + 1$ (\texttt{sigma\_prime}), and in division-free integer form,
\[
(p - 1)\,\sigma(p^k) = p^{k+1} - 1 \qquad (\texttt{sigma\_prime\_pow}).
\]
\item M\"obius inversions modulo \texttt{EqPos}: $\tau * \mu = \zeta$ (\texttt{dConv\_tau\_mu}), $\sigma * \mu = \mathrm{id}$ (\texttt{dConv\_sigma\_mu}), and $\sigma_k * \mu = \mathrm{id}_k$ (\texttt{dConv\_sigmaK\_mu}).
\item \textbf{Cross-Identity:} For all $n \ge 1$,
\[
\sum_{d \mid n} \varphi(d)\,\sigma(n/d) = n\,\tau(n) \qquad (\texttt{dConv\_phi\_sigma}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(1)--(3) follow directly from multiplicativity closure, \texttt{divisors\_prime\_pow\_perm}, the telescoping integer geometric sum lemma \texttt{geom\_sum\_int}, and \texttt{mobius\_inversion\_iff}. For~(4), associativity, commutativity, and $\mu * \zeta = \varepsilon$ yield
\[
\varphi * \sigma = (\mu * \mathrm{id}) * (\mathrm{id} * \zeta) = (\mu * \zeta) * (\mathrm{id} * \mathrm{id}) = \mathrm{id} * \mathrm{id},
\]
and $(\mathrm{id} * \mathrm{id})(n) = \sum_{d \mid n} d \cdot (n/d) = \sum_{d \mid n} n = n\,\tau(n)$.
\end{proof}

\section{Liouville's Function $\lambda$ and Squarefree Counting}

Define Liouville's function $\lambda(n) := (-1)^{\Omega(n)}$ for $n \ge 1$ and $\lambda(0) = 0$ (\texttt{liouville}), the square indicator $\mathbf{1}_{\square}(n) := [n > 0 \land \text{$n$ is a square}]$ (\texttt{sqInd}), and $|\mu(n)| := [\text{$n$ is squarefree}]$ (\texttt{absMu}).

\begin{theorem}[Liouville and $|\mu|$ Identities]
\leavevmode
\begin{enumerate}
\item $\lambda$ is completely multiplicative (\texttt{liouville\_isCompletelyMultiplicative}), satisfies $\lambda(p^k) = (-1)^k$ (\texttt{liouville\_prime\_pow}), and satisfies $\lambda(n)^2 = 1$ for all $n \ge 1$ (\texttt{liouville\_sq}).
\item \textbf{Divisor Sum of Liouville's Function:} $\lambda * \zeta = \mathbf{1}_{\square}$ modulo \texttt{EqPos}, i.e., for all $n \ge 1$,
\[
\sum_{d \mid n} \lambda(d) = \begin{cases} 1 & \text{if $n$ is a perfect square,} \\ 0 & \text{otherwise} \end{cases}
\qquad (\texttt{dConv\_liouville\_zeta}).
\]
\item \textbf{M\"obius Inversion:} $\lambda = \mathbf{1}_{\square} * \mu$ modulo \texttt{EqPos} (\texttt{liouville\_eq\_dConv\_sqInd\_mu}).
\item \textbf{Dirichlet Inverse:} $\lambda^{-1} = |\mu|$ modulo \texttt{EqPos} (\texttt{dInv\_liouville\_eq\_absMu}), equivalently $\lambda * |\mu| = \varepsilon$ (\texttt{dConv\_liouville\_absMu}).
\item \textbf{Squarefree Divisor Count:} For all $n \ge 1$, $\sum_{d \mid n} |\mu(d)| = 2^{\omega(n)}$ (\texttt{dConv\_absMu\_zeta}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is immediate from \texttt{bigOmega\_mul} and \texttt{bigOmega\_pow}. For~(2), both $\lambda * \zeta$ and $\mathbf{1}_{\square}$ are multiplicative (using \texttt{isSquare\_mul\_coprime\_iff}), and on a prime power $p^k$ the alternating sum $\sum_{i=0}^k (-1)^i$ equals $[k \equiv 0 \pmod{2}]$ (\texttt{listSumInt\_alt\_range}), matching \texttt{isSquare\_prime\_pow\_iff}. Part~(3) applies \texttt{mobius\_inversion\_iff}. Part~(4) applies \texttt{dInv\_of\_completelyMultiplicative} to $\lambda$, giving $\lambda^{-1}(n) = \mu(n)\lambda(n)$, which equals $(-1)^{2\Omega(n)} = 1$ when $n$ is squarefree and $0$ otherwise. For~(5), both $|\mu| * \zeta$ and $2^{\omega(\cdot)}$ are multiplicative, and on $p^k$ ($k \ge 1$) only $i = 0, 1$ contribute, giving $1 + 1 = 2 = 2^{\omega(p^k)}$.
\end{proof}

As concrete kernel-checked sanity checks, Section~12 verifies $\varphi(12) = 4$, $\mu(6) = 1$, $\mu(12) = 0$, $\tau(12) = 6$, $\sigma(12) = 28$, and $\lambda(12) = -1$ (\texttt{check\_phi\_12} through \texttt{check\_liouville\_12}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{MobiusDirichlet.lean} (2{,}538 lines, 110{,}207 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 34 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}; every declaration depends exclusively on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Commutativity of $*$ & \texttt{dConv\_comm} & \texttt{propext, Classical.choice, Quot.sound} \\
Associativity of $*$ & \texttt{dConv\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
Left identity $\varepsilon * f = f$ & \texttt{dConv\_id\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Right identity $f * \varepsilon = f$ & \texttt{dConv\_id\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Left distributivity & \texttt{dConv\_add\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Right distributivity & \texttt{dConv\_add\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Uniqueness of inverse & \texttt{dInv\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit iff $f(1) = \pm 1$ & \texttt{isUnit\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Inverse of convolution & \texttt{dInv\_dConv} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $f * g$ & \texttt{isMultiplicative\_dConv} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $f^{-1}$ & \texttt{isMultiplicative\_dInv} & \texttt{propext, Classical.choice, Quot.sound} \\
Prime-power criterion & \texttt{eqPos\_of\_isMultiplicative\_prime\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $\mu$ & \texttt{mu\_isMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
Identity $\mu * \zeta = \varepsilon$ & \texttt{dConv\_mu\_zeta} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mu = \zeta^{-1}$ & \texttt{mu\_eq\_dInv\_zeta} & \texttt{propext, Classical.choice, Quot.sound} \\
M\"obius inversion iff & \texttt{mobius\_inversion\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
M\"obius inversion sum form & \texttt{mobius\_inversion\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
$h^{-1} = \mu \cdot h$ (comp. mult.) & \texttt{dInv\_of\_completelyMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
Gauss sum $\varphi * \zeta = \mathrm{id}$ & \texttt{dConv\_phi\_zeta} & \texttt{propext, Classical.choice, Quot.sound} \\
$\varphi = \mu * \mathrm{id}$ & \texttt{phi\_eq\_dConv\_mu\_id} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $\varphi$ & \texttt{phi\_isMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
$\varphi(p^k) = p^k - p^{k-1}$ & \texttt{totient\_prime\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $\tau$ & \texttt{tau\_isMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicativity of $\sigma$ & \texttt{sigma\_isMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
$(p-1)\sigma(p^k) = p^{k+1}-1$ & \texttt{sigma\_prime\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
$\tau * \mu = \zeta$ & \texttt{dConv\_tau\_mu} & \texttt{propext, Classical.choice, Quot.sound} \\
$\sigma * \mu = \mathrm{id}$ & \texttt{dConv\_sigma\_mu} & \texttt{propext, Classical.choice, Quot.sound} \\
$\varphi * \sigma = \mathrm{id}\cdot\tau$ & \texttt{dConv\_phi\_sigma} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda$ completely mult. & \texttt{liouville\_isCompletelyMultiplicative} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda * \zeta = \mathbf{1}_{\square}$ & \texttt{dConv\_liouville\_zeta} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda = \mathbf{1}_{\square} * \mu$ & \texttt{liouville\_eq\_dConv\_sqInd\_mu} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda^{-1} = |\mu|$ & \texttt{dInv\_liouville\_eq\_absMu} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda * |\mu| = \varepsilon$ & \texttt{dConv\_liouville\_absMu} & \texttt{propext, Classical.choice, Quot.sound} \\
$|\mu| * \zeta = 2^{\omega}$ & \texttt{dConv\_absMu\_zeta} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 34 audited declarations in \texttt{MobiusDirichlet.lean} (namespace \texttt{MobiusDirichlet}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}